\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=6.16in,textheight=8.94in,top=1.06in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.91]{inconsolata}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{16344C}
\definecolor{accent}{HTML}{006763}
\usepackage[colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={From Curve Periods to Two-Sided Finite-Prime Digit Bounds},
  pdfauthor={Mick Darling},pdfsubject={Diophantine approximation, curve periods and digit expansions}]{hyperref}
\pdftrailerid{}
\titleformat{\section}{\Large\bfseries\color{ink}}{\color{accent}\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt}{4pt}
\setlist[enumerate]{leftmargin=1.8em,topsep=4pt,itemsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\usepackage{array,needspace}
\DisableLigatures{encoding=T1,family=zi4}
\newcommand{\id}[1]{{\upshape\ttfamily #1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{\color{ink}#1}\enspace}
\newcommand{\aside}[1]{\par\smallskip\noindent #1\par}
\newcommand{\thead}[1]{\textbf{\color{ink}#1}}
\newenvironment{ledger}[1]{\begin{center}\small\renewcommand{\arraystretch}{1.16}\setlength{\tabcolsep}{4pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}#1@{}}\toprule}{\bottomrule\end{tabular*}\end{center}}
\newcommand{\sourcefile}[2]{\multicolumn{3}{@{}l}{\color{accent}\bfseries\strut\id{#1}}\\*}
\newcommand{\entry}[3]{#1&\id{#2}&#3\\}
\newcommand{\indexhead}{\toprule\thead{Line}&\thead{Declaration}&\thead{Conclusion}\\\midrule}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{23}{26}\selectfont\bfseries\color{ink} From Curve Periods to Two-Sided\\
Finite-Prime Digit Bounds\par}
\vspace{10pt}
{\large Mick Darling}\quad\textperiodcentered\quad Dollhouse Research\\[3pt]
{\small\href{https://orcid.org/0009-0008-7116-1393}{ORCID 0009-0008-7116-1393}\quad\textperiodcentered\quad 14 December 2026}
\end{center}
\noindent{\color{accent}\rule{\linewidth}{.7pt}}
\begin{list}{}{\leftmargin=1.25em\rightmargin=1.25em\topsep=5pt}
\item\small
\textbf{\color{ink}Abstract.}
OpenAI's public \id{CurvePeriods} development in \id{openai/math} (revision
\id{0a7d702b}) proves a subspace theorem for curve periods in Lean~4.
For integer vectors the theorem gives a finite cover by exceptional subspaces.
We extend this formalization using classical Diophantine approximation
to pass from the cover to a two-sided bound on repeated blocks for every irrational real element of the curve-period field. The bound
retains the full prime powers supported on a finite set in both the prefix
difference and the written denominator. We also construct a nonsingular
affine cover with a compact integration path for every $B(a/m,b/m)$
with positive integers $a,b,m$. This geometric construction uses 43 unchanged upstream modules.
The full reduction uses 951, compiled on a Mac Studio in 2~h 25~min with a peak sampled group RSS of 15.53~GiB. We obtain digit bounds for $\pi$, $\log 2$,
$\arctan(1/2)$, $\Omega$ and $\pi/\Omega$. Lean checks the first four
unconditionally, using a separate lemniscate argument for $\Omega$.
For the quotient, Lean assumes irrationality, which we prove classically.
For separated tuples of reduced approximants to $\Omega$, we lower the
valuation profile count from $(4k+1)^{|S|}$ to $(3k+1)^{|S|}$.
\end{list}
\section{Introduction and main results}
OpenAI's \id{openai/math} release of \id{CurvePeriods} at \id{0a7d702b} gives the
subspace theorem for curve periods. It also gives ordinary irrationality
exponents and specializes polynomial and simultaneous approximation to $\pi$~\cite{oai}. Its integer theorem
places exceptional vectors in finitely many proper rational subspaces.
This result does not address repeated digits, regular beta covers or the length of separated tuples. How much shorter must a repeated
block be when both integers in the associated fraction contain large
prime powers? How can one place a whole family of beta integrals in the
field without singularities along the integration path?

We extend the formalization in Lean~4~\cite{companion}. Following Yu's equal-block argument~\cite{yu}, we keep the original pair of integers. If a block repeats, those integers
are determined by the two prefixes, even when the fraction reduces.
The next step is geometric. A single substitution clears the two endpoint
singularities and supplies a regular differential on a smooth affine curve.
Together these steps connect the abstract theorem to explicit digit
inequalities. For separated approximants we sharpen a different argument
by exploiting coprimality before selecting a common valuation profile.

\lead{I. Written fractions and repeated blocks.} Let $x$ be an irrational real element of the curve-period field. For a finite prime set $S$, put $s_S(n)=\prod_{\ell\in S}\ell^{v_\ell(n)}$ for $n>0$. For base $d\ge2$ with all its primes in $S$, suppose two blocks of length $L$ agree at positions $i$ and $i+s$, where $s\ge1$. Put $p=\lfloor d^{i+s}x\rfloor-\lfloor d^i x\rfloor$. For each $\varepsilon>0$ and all sufficiently large $i+s$, the reduction gives
\[
 L+\log_d s_S(|p|)+\log_d s_S(d^s-1)<s+\varepsilon(i+s).
\]
The same cutoff works for every shift and overlap. More generally, a finite cover by proper rational subspaces for the two-coordinate product in Theorem 1 suffices. We use unreduced fractions.

\lead{II. A compact beta construction.} Set $D(s)=s^m+(1-s)^m$. The cover $Z^m=D(s)^{-1}$ removes both endpoint singularities after substitution. Using 43 unchanged OpenAI modules in \id{BetaPeriodsDirect}, we obtain $B(a/m,b/m)$ in the period field for all positive integers $a,b,m$.

\Needspace{6\baselineskip}\lead{III. Specializations.} Define $\Omega=B(1/4,1/2)/2$. We obtain digit bounds for $\pi,\log 2,\arctan(1/2),\Omega$ and $\pi/\Omega$. The first three follow unconditionally in \id{Ridout2Oai}. The independent \id{Ridout2Omega} argument proves the fourth unconditionally. For $\pi/\Omega$, \id{Ridout2Beta} assumes irrationality, which we prove outside Lean using Chudnovsky's theorem~\cite{vidunas}. The unified beta file keeps irrationality explicit, including for $B(1/5,1/5)$ and $B(1/7,1/7)$. The value $B(1,1)=1$ rules out a universal deduction from membership.

\lead{IV. Counting separated tuples.} In \id{SignedBins}, a decodable color for two disjoint valuation bins lowers the color count from $(4k+1)^{|S|}$ to $(3k+1)^{|S|}$. For $\Omega$ this excludes tuples of length $(m-1)(3k+1)^{|S|}+1$ under the original separation and height conditions. Section 6 gives all parameters explicitly. The subspace argument gives no explicit last exceptional denominator.

\lead{Prior work and computation.} Ridout's theorem supplies the classical
finite-prime precedent~\cite{ridout}. Yu obtained a two-sided bound for
$\pi$~\cite{yu}. Our earlier work treats the lemniscate period, angles
and real CM periods~\cite{omega,angles,cm}. Here \id{Ridout2} separates
the arithmetic from the source of the cover. OpenAI's theorem provides
that cover for the general period field. Its 951-module dependency set,
including the 43 above, compiled locally on a Mac Studio in 2~h 25~min
with 15.53~GiB peak sampled group RSS. Both \id{Ridout2Oai} and \id{Ridout2Beta} use this same set.

\section{The curve-period subspace interface}
\subsection{Written denominators}
Let $S\subset\mathbb N$ be finite, let $T$ be its prime members, and write $v_\ell(n)$ for the factorization exponent at $\ell$. The module \id{Ridout2.SmoothPart} defines \id{Ridout2.smoothPart} by filtering the index set before taking the product. In our notation,
\[
 s_S(n)=\prod_{\ell\in T}\ell^{v_\ell(n)},\qquad
 s_S(0)=1,\qquad c_S(n)=\lfloor n/s_S(n)\rfloor .
\]
Here the factorization of zero is the zero function. For $n>0$, $s_S(n)$ divides $n$ and $c_S(n)s_S(n)=n$. Both factors are positive. Adding a nonprime has no effect. For $z\in\mathbb Z\setminus\{0\}$, normalization by $|\ell|_\ell=\ell^{-1}$ gives $\prod_{\ell\in T}|z|_\ell=s_S(|z|)^{-1}$.

Write $R(x)$ for \id{Ridout2.RidoutBound}. For every finite $S$ and real $\varepsilon>0$, there exists a natural number $Q\ge2$ such that for all $p\in\mathbb Z\setminus\{0\}$ and $q\in\mathbb N$ with $q\ge Q$,
\[
 s_S(|p|)s_S(q)\,q^{-(2+\varepsilon)}<|x-p/q|. \tag{1}
\]
The displayed $q$ is the written denominator. For an integer $d\ge2$, the real supremum in \id{Ridout2.fixedBaseExponent} is
\[
 E_d(x)=\sup\{\nu>0:\ \forall N\in\mathbb N\ \exists n\ge N\ \exists p\in\mathbb Z,\
 |x-p/d^n|<(d^n)^{-\nu}\}.
\]
This definition permits $p=0$ and equality of the approximant with the target. We use this exponent only for irrational targets.

\subsection{Two ways to measure approximation}
With $S=\varnothing$ the scale is $q^{-2-\varepsilon}$. For $q=d^n$ supported on $S$, the factor $s_S(q)=q$ saves a power of $q$. More generally, for $p\ne0$ and $q>0$,
\[
 \frac{s_S(|p|)s_S(q)}{q^{2+\varepsilon}}
 =\frac{|p/q|\,q^{-\varepsilon}}{c_S(|p|)c_S(q)}.
\]
Thus a violation at large $q$ already controls $p/q$, as we show next.

\subsection{The upstream theorem}
Use the namespace prefix \id{OAI.NumberTheory.Transcendence} for \id{Curves} and \id{CurvePeriods}. Let $F\subset\mathbb C$ be the public \id{CurvePeriods.curvePeriodField} defined in \id{ApproximationAndSubspace.lean} at line 22. It is generated over $\overline{\mathbb Q}$ by iterated integrals described in Section 4. At the 12 December 2026 revision \id{0a7d702b}, line 186 gives \id{CurvePeriods.integer\_subspace}~\cite{oai}.

Let $n\ge2$. Take $n$ independent rows of a complex matrix $A$ with entries in $F$ and, at each $\ell\in T$, $n$ independent rows of $B_\ell$ over the $\ell$-adic algebraic closure with entries algebraic over $\mathbb Q$. For every $\eta>0$, a finite union of proper rational subspaces contains every $0\ne v\in\mathbb Z^n$ satisfying
\[
 \prod_{j=1}^n |(Av)_j|\,\prod_{\ell\in T}\prod_{j=1}^n |(B_\ell v)_j|_\ell
 \le \|v\|_\infty^{-\eta}. \tag{2}
\]
No primitivity assumption is imposed.

\section{From a finite cover to repeated digits}
\begin{theorem} Let $x\in\mathbb R$ be irrational. Suppose that for each finite set $T$ of primes and every $\eta>0$, a finite union of proper rational subspaces of $\mathbb Q^2$ covers every nonzero $(q,p)\in\mathbb Z^2$ for which
\[
 \underbrace{|xq-p|\,|q|\prod_{\ell\in T}|q|_\ell |p|_\ell}_{P_T(q,p)}
 \le H(q,p)^{-\eta},\qquad H(q,p)=\max(|q|,|p|).
\]
Then $R(x)$ holds. In particular it holds whenever the complex image of this irrational $x$ lies in $F$.

\end{theorem}
\begin{proof}
\emph{Obtaining the scalar hypothesis.}
Apply (2) to the denominator-first column and the matrices
\[
 v=\binom{q}{p},\qquad A=\begin{pmatrix}x&-1\\1&0\end{pmatrix},
 \qquad B_\ell=I_2.
\]
The determinant at infinity is one. At the finite places the entries are rational, and embedding an integer in the algebraic closure preserves its norm. The two archimedean rows give $xq-p$ and $q$. This proves the precise hypothesis \id{Ridout2.TwoPlaceCover}, including the coordinate axes.

\lead{The reduction.}
Fix $S,\varepsilon$ and take the cover for its prime members with $\eta=\varepsilon/2$. Each proper subspace contains at most one vector $(1,r)$ with $r\in\mathbb Q$, since two different such vectors span the plane. The finite set of slopes has positive distance from $x$. Choose a common lower bound $\delta>0$ on these distances, taking $\delta=1$ for the empty set.

Suppose (1) fails for $q\ge2$ and $p\ne0$. Put $y=p/q$. The two facts $s_S(|p|)\le |p|$ and $s_S(q)\le q$ give
\[
 |x-y|\le |y|q^{-\varepsilon},\qquad
 P_T(q,p)=\frac{q^2|x-y|}{s_S(|p|)s_S(q)}\le q^{-\varepsilon}.
\]
Choose $q$ large enough that $q>2|x|$ and $q^{-\varepsilon}<\min(1/2,\delta/(2|x|))$. Then $|y|\le |x|+|y|/2$, so $|y|\le2|x|$ and $|x-y|<\delta$. Also $|p|\le q^2$. Consequently
\[
 P_T(q,p)\le q^{-\varepsilon}\le H(q,p)^{-\varepsilon/2}.
\]
The cover places $(q,p)$ in a proper subspace. Scaling by $1/q$ puts $(1,y)$ there, contradicting the gap. The size conditions depend only on $x,S,\varepsilon$ and the chosen cover. This proves (1).\end{proof}

\aside{\textbf{Where effectivity stops.} The proof uses a gap from a finite set of rational slopes. The upstream existence theorem supplies no list of those slopes from which to compute a last exception.}

\subsection{The two smooth factors of a repetition}
For $d\ge2$ put $A_j=\lfloor d^j x\rfloor$ and $e_j=A_{j+1}-dA_j$. These are signed floors, so this convention also works for negative $x$. The first fractional digit has index zero. Say that blocks agree if $e_{i+s+j}=e_{i+j}$ for all $0\le j<L$, and define
\[
 p=A_{i+s}-A_i,\qquad q=d^i(d^s-1).
\]
Both the difference and the denominator refer to the original prefixes. Reducing this fraction would obscure their separate contributions.

\begin{theorem} Assume $x\ne0$ and $R(x)$. Fix an integer $d\ge2$, a finite $S$ containing every prime divisor of $d$, and $\varepsilon>0$. There is $N\in\mathbb N$ such that for all $i,s,L\in\mathbb N$ with $s\ge1$ and $i+s\ge N$, agreement implies
\[
 d^L s_S(|p|)s_S(d^s-1)< d^{s+\varepsilon(i+s)}. \tag{3}
\]
Equivalently,
\[
 L+\log_d s_S(|p|)+\log_d s_S(d^s-1)<s+\varepsilon(i+s). \tag{4}
\]

\end{theorem}
\begin{proof} Subtract the two digit recurrences. At each equal digit the difference of the two floors is multiplied by $d$. Induction gives $A_{i+s+L}-A_{i+L}=d^Lp$. Writing $\{u\}=u-\lfloor u\rfloor$ yields
\[
 d^L(qx-p)=\{d^{i+s+L}x\}-\{d^{i+L}x\},\qquad d^L|qx-p|<1.
\]
This works for $L=0$ and for $L>s$. Since $d^s-1\ge d^s/2$ and $d^{i+s}\ge i+s$, we have $i+s\le2q$ and $q\le d^{i+s}$. Choose $M\in\mathbb N$ with $M>1/|x|$. For $N=2\max(Q,M)$, with $Q$ from (1), the denominator is eligible and $q|x|>1$. Thus $p=0$ is impossible.

Combining the strict approximation estimate with (1) gives
\[
 d^L s_S(|p|)s_S(q)<q^{1+\varepsilon}
 \le d^{i+s+\varepsilon(i+s)}.
\]
Multiplicativity gives $s_S(q)=d^i s_S(d^s-1)$. Cancel $d^i$ to obtain (3), and take the increasing logarithm of base $d$ to obtain (4). All three factors are positive.\end{proof}

\subsection{What survives cancellation}
For the smallest allowed support, every prime dividing $d$ is coprime to $d^s-1$, so the second logarithm vanishes. The first can still shorten the admissible block. For example, if $d^h\mid p$, it contributes at least $h$. Enlarging $S$ can increase either contribution.

\aside{\textbf{Example.} Suppose the first seven decimal digits after the point of $0<x<1$ are $1232323$. The blocks $2323$ at indices one and three overlap. Here $i=1$, $s=2$, $p=123-1=122$ and $q=990$. For $S=\{2,3,5\}$ the two factors in (3) are $2$ and $9$. Reducing $122/990$ to $61/495$ loses the factor two in the numerator. This illustrates the accounting, without assuming that $i+s=3$ exceeds the cutoff.}

\subsection{Supports and exponents}
For $x\ne0$ satisfying $R(x)$ one may drop the numerator factor and allow $p=0$, since $q^{-1-\varepsilon}<|x|$ eventually. Separate numerator and denominator supports follow by taking their union. If $p\ne0$ and both integers are supported on $S$, the error exceeds $q^{-\varepsilon}$ eventually. Indeed, when $|x-p/q|<|x|/2$, (1) at $\varepsilon/2$ gives an error larger than $(|x|/2)q^{-\varepsilon/2}$. The complementary case is immediate.

If $q=c d^n$, $1\le c\le q^\delta$ and $0\le\delta\le1$, the denominator factor is at least $d^n\ge q^{1-\delta}$ for the support of $d$. Hence the error exceeds $q^{-\nu}$ eventually for every $\nu>1+\delta$. At $c=1$ this gives $E_d(x)\le1$. Taking $p=\lfloor d^n x\rfloor$ gives error strictly below $d^{-n}$ at every $n$, proving $E_d(x)=1$ and precluding a strict lower bound at exponent one.

\subsection{Periodic segments and extreme runs}
A segment of length $M$ and period $k\ge1$ starting at $n$ gives agreement of length $M-k$ when $M\ge k$. Dropping both logarithms in (4) gives $M<2k+\varepsilon(n+k)$ for sufficiently large $n+k$. The same conclusion is immediate for $M<k$.

For integer radices $d_j\ge2$ let $Q_n=\prod_{j<n}d_j$. The digit at $j$ is $\lfloor Q_{j+1}x\rfloor-d_j\lfloor Q_jx\rfloor$. For a run of $L$ zeros or of $L$ maximal digits starting at $n$, use $p=\lfloor Q_nx\rfloor$ or $p=\lfloor Q_nx\rfloor+1$, respectively. Write $e=0$ or $1$ in those two cases. The quantity $\lfloor Q_jx\rfloor+e$ is multiplied by $d_j$ at each step, since the next digit is $(d_j-1)e$. Telescoping gives
\[
 (Q_{n+L}/Q_n)|Q_nx-p|
 =\big|Q_{n+L}x-\lfloor Q_{n+L}x\rfloor-e\big|\le1.
\]
The denominator bound implies eventually, uniformly in $L$,
\[
 \log(Q_{n+L}/Q_n)<\log c_S(Q_n)+\varepsilon\log Q_n.
\]
If $\log c_S(Q_n)/\log Q_n\to0$, apply this estimate with $\varepsilon/2$ to get a right side of $\varepsilon\log Q_n$. In constant base with its prime support this gives $L<\varepsilon n$.

\subsection{Controls in the portable core}
\lead{Rational targets.} Every nonzero rational has exact written multiples at arbitrarily large scales. For $x=0$, the right side of (1) is $|p|/q$, strictly above its left side for $q\ge2$. The denominator-only version fails at $p=0$. Thus $R(r)$ for $r\in\mathbb Q$ is equivalent to $r=0$.

\lead{Local factors.} At $z=0$ a nonempty prime product of norms vanishes while $s_S(0)^{-1}=1$. At $z=\ell^2$, divisibility by $\ell$ gives no lower bound $\ell^{-1}$ on its norm. Multiplying the written pair by $h\ge1$ scales the left side of (1) by $s_S(h)^2h^{-2-\varepsilon}\le1$.

\lead{Digits and growth.} The binary digits of $1/2$ begin $1,0$. For $d_j=2j+3$ and $S=\{2\}$ the cofactor share is one for $n\ge1$. More generally, if every $s_S(Q_n)=1$, the limit hypothesis fails. These examples test the hypothesis alone.

\section{A regular differential for rational beta values}
For real $u,v>0$ define
\[
 B(u,v)=\int_0^1 t^{u-1}(1-t)^{v-1}\,dt,\qquad
 \Omega=2\int_0^1\frac{dt}{\sqrt{1-t^4}} .
\]
The real powers on the open interval agree after complexification with the powers in Mathlib's \id{Complex.betaIntegral}. Convergence there yields interval integrability of the real density, and strict interior positivity gives $B(u,v)>0$. In particular these equalities do not rely on assigning a formal value to a divergent integral.

\subsection{A substitution adapted to the common denominator}
\begin{proposition} For positive integers $a,b,m$ put
\[
 D(s)=s^m+(1-s)^m,\qquad z(s)=D(s)^{-1/m},\qquad \tau(s)=s^m/D(s).
\]
Then
\[
 B(a/m,b/m)=\int_0^1 m\,s^{a-1}(1-s)^{b-1}z(s)^{a+b}\,ds. \tag{5}
\]
The new integrand is continuously differentiable on the closed interval, even for $a=1$ or $b=1$.

\end{proposition}
\begin{proof} On $[0,1]$ the two summands in $D$ are nonnegative and never vanish together. In fact $D>0$ on the entire real line. If $s<0$, then $1-s>|s|$, and if $s>1$, then $s>|1-s|$. This proves positivity even for odd $m$. The positive root $z$ is therefore globally $C^1$ and $z^m=D^{-1}$. The function $\tau$ fixes both endpoints. On $0<s<1$,
\[
 \tau'(s)=\frac{m s^{m-1}(1-s)^{m-1}}{D(s)^2}\ge0,\qquad
 \tau=(sz)^m,\quad 1-\tau=((1-s)z)^m.
\]
For $w>0$, $(w^m)^{a/m-1}=w^a/w^m$. Substitute twice and use $z^{2m}=D^{-2}$ in the Jacobian to obtain
\[
 \begin{aligned}
 \tau^{a/m-1}(1-\tau)^{b/m-1}\tau'
 &=s^{a-m}(1-s)^{b-m}z^{a+b-2m}
     m s^{m-1}(1-s)^{m-1}z^{2m}\\
 &=m s^{a-1}(1-s)^{b-1}z^{a+b}.
 \end{aligned}
\]
The monotone substitution theorem requires the derivative and the density identity only on the interior. Endpoint values disappear under interval integration. In the final expression the remaining polynomial exponents are nonnegative integers, proving regularity.\end{proof}

The ratio $\tau(s)/(1-\tau(s))=(s/(1-s))^m$ explains the symmetric choice of parameter. Near zero $\tau$ vanishes to order $m$, and near one $1-\tau$ vanishes to the same order. Each endpoint gets a vanishing order divisible by the denominator of the corresponding exponent.

\aside{\textbf{Why this substitution helps.} The original powers can diverge at either end. The new root has value one at both ends. The same coordinate change therefore gives algebraic endpoints and a single regular differential for every choice of the two numerators.}

\subsection{A single differential on an étale cover}
\begin{theorem} For all positive integers $a,b,m$ the complex image of $B(a/m,b/m)$ belongs to \id{Curves.periods}, hence to \id{Curves.periodField}. Every complex beta integral at positive rational arguments belongs to the latter field.

\end{theorem}
\begin{proof}
\emph{The affine curve and its path.}
Write $K=\overline{\mathbb Q}\subset\mathbb C$ and use $S$ here as a coordinate. Over the open line $D\ne0$, take
\[
 R=K[S,1/D(S)],\qquad A=R[Z]/(Z^m-D(S)^{-1}).
\]
The polynomial $D$ is nonzero since $D(0)=1$. The extension is finite free by monicity. The derivative $mZ^{m-1}$ is a unit since $m$ is invertible and $Z^m$ is a unit. Thus the map to the open line is étale, and the resulting affine curve is smooth with differential rank one. No assertion of projective compactness is needed.

Evaluation $c_s(S)=s$, $c_s(Z)=z(s)$ defines a path of $K$-algebra maps $A\to\mathbb C$. For each $f\in A$ the function $s\mapsto c_s(f)$ is $C^1$ and has algebraic endpoint values. Indeed, on the base it is a polynomial in $s$ times $D(s)^{-n}$ for some $n\ge0$. On the cover it is a polynomial in $z(s)$ with coefficients of that form. These two polynomial inductions preserve all three properties. The endpoint pairs are $(0,1)$ and $(1,1)$.

\lead{A word of length one.}
For a letter $\omega=\sum_j f_j\,dg_j$, put $h_\omega(s)=\sum_j c_s(f_j)(d/ds)c_s(g_j)$. The empty word integrates to one. For a word starting with $\omega$, the recursion is
\[
 I_{\omega w}(t)=\int_0^t h_\omega(s) I_w(s)\,ds.
\]
The public field $F$ adjoins all $I_w(1)$ for such smooth affine algebras and continuous paths admitting a common finite $C^1$ subdivision with algebraic endpoints. Our entire path works in one interval. Use the single letter
\[
 \omega=m S^{a-1}(1-S)^{b-1}Z^{a+b}\,dS.
\]
Since $(d/ds)c_s(S)=1$, equation (5) identifies $I_\omega(1)$ with the required beta value. Clearing the two positive rational denominators by their product and using the real-to-complex identity proves the final assertion.\end{proof}

For $a=b=1$ the form is $mZ^2\,dS$. In particular one gets $5Z^2\,dS$ on the fifth-root cover and $7Z^2\,dS$ on the seventh-root cover. For $(m,a,b)=(4,1,2)$ the form is $4(1-S)Z^3\,dS$. These three examples require no additional charts.

\lead{Dependencies.}
Six direct OAI imports reach 43 unchanged modules, all within the 951-module closure. The four local \id{BetaPeriodsDirect} files contain 17 named analysis theorems and 23 on the curve and field. The proof ends before any appeal to the subspace theorem.

\section{From field membership to digit bounds}
OpenAI proves the field equality in a private Lean lemma~\cite{oai}. Our adapter uses only one inclusion. Induction on the word shows agreement of the two integral recursions. Converting solution points to algebra maps and passing to the generated fields gives \id{Ridout2Oai.period\_inclusion}, placing \id{Curves.periodField} inside $F$. To apply Theorem 1 we still need irrationality.

\subsection{Three direct specializations}
For $\pi$, the membership lemma \id{Curves.pi\_mem\_periodField} and Mathlib's \id{irrational\_pi} give both inputs. For $x\ne0$ real, suppose $a\ne0$ is algebraic and $\exp(ax)$ is algebraic. The logarithm lemma places $ax$ in the internal field and division by $a$ gives membership for $x$. If $x$ were rational, the distinct algebraic arguments $ax,0$ would give the relation
\[
    1\cdot\exp(ax)-\exp(ax)\cdot\exp(0)=0
\]
with nonzero algebraic coefficients, contradicting Lindemann--Weierstrass. The adapter invokes \id{Exponential.ME.}\allowbreak\id{LindemannWeierstrass.assembled}. Set $a=1$ for $x=\log 2$. For $\theta=\arctan(1/2)$ take $a=2\mathrm i$. The complex logarithm formula gives
\[
 \exp(2\mathrm i\theta)=\frac{1+\mathrm i/2}{1-\mathrm i/2}=\frac{3+4\mathrm i}{5}.
\]
Both factors in the quotient have real part one. The Lean proof stops at algebraicity of the quotient. The last equality is elementary.

\subsection{The lemniscate period and its quotient}
Substituting $t=u^4$ gives $B(1/4,1/2)=4\int_0^1(1-u^4)^{-1/2}\,du=2\Omega$. Thus $\Omega>0$, and field operations put $\Omega$ and $\pi/\Omega$ in $F$. Separately, \id{Ridout2Omega.omega\_ridout2} at line 11 transports the unconditional bound from \id{LemniscateDyadic.omega\_twosided\_ridout\_nonzero}~\cite{omega}, which uses Chudnovsky's interpolation minor~\cite{chud}. That adapter also proves (3), (4), the periodic and mixed-radix statements, and $E_d(\Omega)=1$.

\lead{Classical completion for the quotient.} Chudnovsky's result gives transcendence of $\Gamma(1/4)$ over $\mathbb Q(\pi)$~\cite{vidunas}. The beta--gamma identity and reflection give
\[
 2\Omega=\frac{\Gamma(1/4)\sqrt{\pi}}{\Gamma(3/4)}
 =\frac{\Gamma(1/4)^2}{\sqrt{2\pi}},\qquad
 \Gamma(1/4)^4=8\pi\Omega^2 .
\]
If $r=\pi/\Omega$ were rational, then $r\ne0$ and $\Gamma(1/4)^4=8\pi^3/r^2$, a contradiction. Thus the quotient satisfies (1), (3), (4) and $E_d=1$ unconditionally as mathematical consequences. This last irrationality proof is external to the five Lean projects.

The CM companion~\cite{cm} treats the scaled period $\Omega/\sqrt{2}$.
The quotient considered here is a different target. Both Lean definitions of $\Omega$ use the same doubled integral.

\subsection{Why the beta statements retain irrationality}
The constant density gives $B(1,1)=1$. This positive rational-argument
period belongs to $F$. For every $Q$ choose $q\ge\max(2,Q)$ and $p=q$.
Then (1) would give
\[
  0<s_S(q)^2 q^{-2-\varepsilon}<|1-q/q|=0 .
\]
This example rules out deleting the hypothesis throughout the family.
The conditional results for the fifths and sevenths describe the Lean
statements. We make no claim here about the availability of classical
irrationality proofs for those values.

\section{Effective exclusion of separated tuples}
We now specialize to $\Omega$ and impose reduction and separation. The parameter $m$ below is a tuple length, independent of the beta denominator. The module \id{LemniscateDyadic.SignedBins} sharpens the counting step of the existing fixed-profile argument. Only the length changes~\cite{omega}.

\subsection{The exact parameters}
Take finite $S\subset\mathbb N$, $r=|S|$ and $\varepsilon\in\mathbb Q_{>0}$. Define $\eta=\min(\varepsilon,1)$, $\varepsilon'=\eta/2$, $t=\varepsilon'/128$ and
\[
 \begin{aligned}
 k&=\left\lceil\frac{8(r+1)}{\eta}\right\rceil+1,&
 m&=2\left(\left\lceil\frac{100000}{t^8}\right\rceil+1\right),\\
 W&=\left\lceil\frac{8m+16}{t^2}\right\rceil+1+
       \left\lceil\frac6\eta\right\rceil+4,&
 \Delta&=2^{(2m+20)(8m+40)} .
 \end{aligned}
\]
These are \id{binResolution}, \id{tupleLength} at \id{profileStep}, \id{profileMinWeight} and the corresponding \id{separationParameter}. The weights are rational numbers $w_i=\lceil\log q_i\rceil$, with natural logarithms. The ceiling belongs in the weight and the lower bound $W$ applies to the logarithm itself.

\begin{theorem} Put $N=(m-1)(3k+1)^r+1$. There are no $p_i\in\mathbb Z$, $q_i\in\mathbb N$ for $0\le i<N$ satisfying all the following conditions.
\[
 \begin{aligned}
 &i\longmapsto p_i/q_i\ \text{is injective},\qquad
   w_i>\max\left(1,\Delta\prod_{j<i}w_j\right),\\
 &q_i\ge2,\qquad \log q_i\ge W,\qquad p_i\ne0,\qquad \gcd(|p_i|,q_i)=1,\\
 &|\Omega-p_i/q_i|\le
 \left(\prod_{\ell\in S}\ell^{v_\ell(|p_i|)}\right)
 \left(\prod_{\ell\in S}\ell^{v_\ell(q_i)}\right) q_i^{-(2+\varepsilon)} .
 \end{aligned} \tag{6}
\]
The empty product is one. Nonprime indices have factorization exponent zero and contribute one to each product. They still count in $r$. The direction of the weak error inequality is the failure direction of (1).

\end{theorem}
\subsection{Two distinct savings}
\begin{ledger}{lccc}
\thead{Encoding}&\thead{Colors $C$}&\thead{First length}&\thead{Refined length}\\
\midrule
Two coordinates & $(2k+1)^{2r}$ & $mC$ & ---\\
Symmetric offset $2k$ & $(4k+1)^r$ & $mC$ & $(m-1)C+1$\\
Signed offset $k$ & $(3k+1)^r$ & $mC$ & $(m-1)C+1$\\
\end{ledger}
For $r>0$, $3k+1<4k+1<(2k+1)^2$. For either offset the refined count saves $C-1$ entries. The last row uses the smaller offset permitted by the bound on the denominator bin.

\subsection{Decoding a common valuation profile}
\begin{proof}[Proof of Theorem 5] Suppose (6) holds. First, $\log q_i\ge W$ gives $q_i\ge8$ and $q_i^{-\varepsilon}\le e^{-6}<1/8$. As in Theorem 1 the error is at most $|p_i/q_i|/8$. Since $\Omega\le4$ by comparison with $2\int_0^1(1-t)^{-1/2}\,dt$, we get $|p_i/q_i|\le8$. Hence $|p_i|\le q_i^2$ and the error is at most one.

For $\ell$ prime, put $\lambda_\ell(n)=v_\ell(n)\log\ell$ and take zero for a nonprime. At a fixed index, suppress $i$ and form
\[
 u_\ell=\left\lfloor k\frac{\lambda_\ell(|p|)}{\log q}\right\rfloor,\qquad
 v'_\ell=\left\lfloor k\frac{\lambda_\ell(q)}{\log q}\right\rfloor .
\]
Because $\lambda_\ell(n)\le\log n$ for positive $n$, these lie in $[0,2k]$ and $[0,k]$, respectively. Coprimality forces at least one to vanish. This is where reduction is used, before choosing any subtuple.

\lead{A reversible color.}
For an integer $D\ge k$, assign $c=D+u_\ell-v'_\ell\in\{0,\ldots,2k+D\}$. Decode by
\[
 (u_\ell,v'_\ell)=\bigl(\max(c-D,0),\max(D-c,0)\bigr).
\]
The code records rounded values. A positive rate below $1/k$ may round to zero without ambiguity. Without disjointness, $(1,1)$ and $(0,0)$ would both have code $D$.

For $D=k$ there are $C=(3k+1)^r$ possible color vectors. If each fiber had at most $m-1$ entries, the total would be at most $(m-1)C<N$. Sort $m$ indices of one fiber in their original order. The strict thresholds survive because omitting earlier weights greater than one only decreases their product. All pointwise hypotheses persist. For general $D\ge k$ the same proof works whenever $N>(m-1)(2k+D+1)^r$. Taking $D=2k$ recovers the symmetric count.

\lead{Why rounding leaves enough exponent.}
On the selected subtuple let $a_{\ell,p}=u_\ell/k$, $a_{\ell,q}=v'_\ell/k$ be the decoded lower rates. Their positive supports are disjoint. Write $U$ for their combined sum and $P$ for the prime members of $S$. Each true rate lies in $[a,a+1/k)$, whence
\[
 U\le\frac{\log(s_S(|p_i|)s_S(q_i))}{\log q_i}
 \le U+\frac{2|P|}{k}\le U+\eta/2,\qquad U\le 2+1 .
\]
Set $\nu=\max(0,2+\eta/2-U)$. The error bound in (6) gives error at most $q_i^{-\nu}$ when $\nu>0$, and the numerator estimate handles $\nu=0$. Thus $2+\varepsilon'\le\nu+U\le3$. Each positive rate supplies the corresponding valuation lower bound after multiplication by $\log q_i$. Also $w_i\ge\log q_i\ge W$ implies the required minimum weight at $\varepsilon'$. These are precisely the inputs of \id{fixed\_profile\_impossible} in \id{SiegelLandauProfiles.lean} at 160, contradicting the existence of this $m$-tuple.\end{proof}

\aside{\textbf{Sharpness and controls.} Projection onto the second factor of an $(m-1)\times C$ array attains capacity for arbitrary colorings. This establishes no arithmetic optimality. For $S=\{2\}$ and $\varepsilon=1$, $k=17$ and the color counts are $1225,69,52$. Empty $S$ gives length $m$. For nonprimes alone, a separate theorem gives $m$ as well. No bound on the last bad denominator follows.}

\Needspace{12\baselineskip}
\section{Verification and computational cost}
The companion repository pins Lean~4.34.1 and Mathlib
\id{d13f23b7}. The portable core has 78 explicit theorems in six files,
the two signed-bin modules have 23, and the four direct beta modules
have 40. Each of \id{Ridout2Oai} and \id{Ridout2Beta} contributes
23 theorems. The separate \id{Ridout2Omega} adapter contributes six.
The repository records source hashes, import sets and verification results
in machine-readable form.

\subsection{Which declarations used which axioms?}
Write $A$ for \id{[propext, Classical.choice, Quot.sound]}, $P$ for \id{[propext]} and $PQ$ for \id{[propext, Quot.sound]}. Counts below are from the recorded axiom prints. The union in each row is $A$. An empty list means that the declaration uses no axioms.

\begin{ledger}{lrrrrrl}
\thead{Inspection}&\thead{Total}&\thead{$A$}&\thead{$PQ$}&\thead{$P$}&\thead{Empty}&\thead{Scope}\\
\midrule
Core & 98 & 96 & 1 & 1 & 0 & Named declarations\\
Signed bins & 31 & 25 & 4 & 0 & 2 & Named declarations\\
Direct beta & 85 & 82 & 0 & 2 & 1 & All local constants\\
OAI interface & 7 & 7 & 0 & 0 & 0 & Five main, two optional\\
Period adapter & 24 & 23 & 0 & 0 & 1 & Includes a generated rule\\
Omega adapter & 6 & 6 & 0 & 0 & 0 & All six theorems\\
Unified beta & 23 & 23 & 0 & 0 & 0 & All local constants\\
\end{ledger}

\subsection{The replay boundary}
The saved \id{leanchecker -v} logs record the six core modules, the two signed-bin modules, the four direct beta modules, the upstream subspace module, \id{Ridout2Oai} and \id{Ridout2Beta}. Replay checked these targets against compiled imports. The optional \id{PiApproximation} was built and its two endpoints inspected. It was outside the targeted OAI replay. The separate lemniscate adapter has its own six-theorem receipt.

The checks used only standard Lean axioms. No external Comparator or
Nanoda run was performed. Kernel replay checks formal declarations against
their imports. It does not check the prose or the classical argument
for the irrationality of the quotient.

\Needspace{22\baselineskip}
\subsection{The Mac Studio run}
The Apple M4 Max Mac Studio had 128 GiB of memory. The OpenAI source was pinned at \id{0a7d702b}. The first timed segment ended after 233 modules. The next added 718. The optional $\pi$ target added one. Each row gives Darwin wall time and maximum resident set size for the invocation. The final column gives the largest sampled sum of resident sizes across the process group.

\begin{ledger}{lrrr}
\thead{Segment}&\thead{Wall seconds}&\thead{Darwin RSS, bytes}&\thead{Group RSS, bytes}\\
\midrule
Initial segment & 1,498.34 & 1,738,702,848 & 10,728,718,336\\
Main continuation & 7,210.65 & 7,531,642,880 & 16,670,031,872\\
Optional target & 66.84 & 2,950,840,320 & 3,843,325,952\\
Main root replay & 110.62 & 5,818,630,144 & 6,518,194,176\\
Adapter replay & 677.65 & 5,817,876,480 & 6,517,489,664\\
\end{ledger}
The cold-start sum is $1{,}498.34+7{,}210.65=8{,}708.99$ seconds, or 2 h 25 min 8.99 s. With the optional target it is 8,775.83 seconds. The sum includes work lost at the stop and excludes idle time between sessions, cloning, audits and replays. The sampled group peak was 15.53~GiB. Shared pages can count more than once, and sampling can miss spikes.

The unified \id{Ridout2Beta} build reused the compiled 951 modules.
It took a further 413.25~s with a Darwin maximum RSS of
6,833,405,952 bytes. This is an incremental measurement. The separate
direct membership build took 769.03~s. Its 43 upstream modules do
not include the subspace theorem.

\section{Methodology, Tooling, and Verification}\label{sec:methods}
Mick Darling directed the work at Dollhouse Research. A cross-family
multi-agent workflow involving OpenAI Codex, Anthropic Claude and
Google Antigravity supported mathematical development, Lean proof
construction, literature comparison and critical review. AI systems
drafted most of the manuscript.

DollhouseMCP supplied two portable modular ensembles. We used
\id{lean4-paper-alignment-redteam} to compare the paper's claims
with the Lean declarations and \id{lean4-proof-rigor-team} to review
the proofs. The \id{proof-skeptic} and \id{research-claims-fact-checker}
roles challenged deductions and checked citations.
The \id{diophantine-transcendence-referee} role focused on the
number theory. The \id{lean4-formalization-auditor} role examined how
the Lean statements express the mathematical hypotheses.
For an overview of the tools, see
\href{https://dollhouseresearch.com/research/mathematical-tooling/}{dollhouseresearch.com/research/mathematical-tooling/}.

We extend OpenAI's \id{CurvePeriods} development in \id{openai/math}
at \id{0a7d702b} and use Mathlib at \id{d13f23b7}.
Formal soundness rests on the Lean~4.34.1 kernel. The project contains
zero \id{sorry} proofs. The recorded inspections found only the standard
axioms \id{[propext, Classical.choice, Quot.sound]}. The targeted
\id{leanchecker -v} runs replayed 17 modules against compiled imports.
No external Comparator or Nanoda check was run.

For $\pi/\Omega$, Lean proves field membership and derives the digit
bounds under an irrationality hypothesis.
Section~5 supplies the classical proof of irrationality outside Lean.
The kernel does not check the exposition or attribution.
The companion~\cite{companion} includes the
\href{https://github.com/DollhouseMCP/ridout2-beta-digit-bounds/blob/95f30e2c8f36f34b5a441fa68752bb7fe937808f/anc/AI-METHODOLOGY.md}{\id{anc/AI-METHODOLOGY.md}} disclosure and the verification records.

\Needspace{29\baselineskip}\section{Declaration index}
Paths are relative to the companion repository. Each number is the first
line of the declaration. The upstream namespace begins with
\id{OAI.NumberTheory.Transcendence.CurvePeriods}. The adapter files
use their file stems as namespaces. We list selected steps in the
general arguments and every theorem of both period adapters.
Write $\theta=\arctan(1/2)$, $B_{a,b;m}=B(a/m,b/m)$,
$B_j=B(1/j,1/j)$ and $\rho=\pi/\Omega$.

\subsection{Upstream results, arithmetic and geometry}
\par\smallskip\begingroup\fontsize{9.4}{10.15}\selectfont
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.00}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rll@{}}
\indexhead
\sourcefile{periods/OAI/NumberTheory/Transcendence/CurvePeriods/ApproximationAndSubspace.lean}{OAI.NumberTheory.Transcendence.CurvePeriods}
\entry{22}{curvePeriodField}{Public field $F$}
\entry{60}{irrationality\_exponent}{Ordinary exponent two}
\entry{68}{polynomial\_approximation}{Polynomial approximation}
\entry{92}{simultaneous\_approximation}{Simultaneous approximation}
\entry{149}{projective\_subspace}{Projective subspace theorem}
\entry{186}{integer\_subspace}{Integer subspace theorem (2)}
\addlinespace[3pt]
\sourcefile{periods/OAI/NumberTheory/Transcendence/CurvePeriods/PiApproximation.lean}{OAI.NumberTheory.Transcendence.CurvePeriods.PiApproximation}
\entry{14}{polynomial\_approximation}{Polynomial case for $\pi$}
\entry{35}{simultaneous\_approximation}{Simultaneous case for $\pi$}
\addlinespace[3pt]
\sourcefile{Ridout2/SmoothPart.lean}{Ridout2}
\entry{14}{smoothPart}{Supported part $s_S$}
\entry{153}{prod\_padic\_int}{Product of finite norms}
\addlinespace[3pt]
\sourcefile{Ridout2/CoverToRidout.lean}{Ridout2}
\entry{45}{RidoutBound}{Written bound (1)}
\entry{89}{TwoPlaceCover}{Scalar cover}
\entry{132}{cover\_gap}{Gap from rational slopes}
\entry{181}{ridout\_of\_cover}{Theorem 1}
\entry{238}{s\_unit\_of\_ridout}{Bound for $S$-units}
\entry{384}{fixed\_base\_exponent\_of\_ridout}{Fixed-base exponent one}
\addlinespace[3pt]
\sourcefile{Ridout2/DigitBlocks.lean}{Ridout2}
\entry{21}{prefixDiff}{Difference of prefixes}
\entry{24}{EqualBlocks}{Block agreement}
\entry{120}{two\_sided\_blocks\_pow}{Power bound (3)}
\entry{141}{block\_pow\_iff\_logb}{Equivalence of (3) and (4)}
\entry{152}{two\_sided\_blocks\_logb}{Logarithmic bound (4)}
\entry{181}{uniform\_periodic\_of\_ridout}{Periodic segments}
\entry{310}{mixed\_radix\_runs}{Mixed-radix runs}
\addlinespace[3pt]
\sourcefile{Ridout2/NegativeControls.lean}{Ridout2}
\entry{21}{nonzero\_rational\_fails}{Nonzero rational targets}
\entry{40}{rational\_ridout\_iff}{Rational classification}
\addlinespace[3pt]
\sourcefile{periods/BetaPeriodsDirect/RegularBeta.lean}{BetaPeriodsDirect}
\entry{46}{beta\_one\_one\_eq\_one}{$B(1,1)=1$}
\entry{136}{beta\_eq\_regular}{Proposition 3}
\entry{144}{beta\_quarter\_eq}{$B(1/4,1/2)=2\Omega$}
\addlinespace[3pt]
\sourcefile{periods/BetaPeriodsDirect/CurveMembership.lean}{BetaPeriodsDirect}
\entry{24}{coverEq}{Equation of the cover}
\entry{41}{smooth}{Smooth affine curve}
\entry{136}{path\_regular}{Path regularity}
\entry{149}{pull}{Pullback of the form}
\entry{158}{beta\_mem\_periods}{A word of length one}
\entry{167}{beta\_rational\_mem\_periodField}{Field membership}
\entry{176}{betaQ\_mem\_periodField}{Positive rational arguments}
\bottomrule\end{tabular*}\par
\endgroup
\Needspace{25\baselineskip}\subsection{The period adapter}
The fourteen conclusions starting at line 155 require no irrationality hypothesis.
\par\smallskip\begingroup\fontsize{9.4}{10.15}\selectfont
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.00}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rll@{}}
\indexhead
\sourcefile{periods/Ridout2Oai.lean}{Ridout2Oai}
\entry{14}{pair\_height}{Sup norm of the integer pair}
\entry{25}{norm\_at\_prime}{Isometry on integer inputs}
\entry{29}{curvePeriod\_cover}{Membership implies a cover}
\entry{76}{curvePeriod\_ridout}{Membership and irrationality give $R$}
\entry{83}{integral\_word}{Equality of word integrals}
\entry{92}{period\_inclusion}{Internal field included in $F$}
\entry{102}{exp\_criterion}{Exponential criterion}
\entry{122}{log2\_data}{$\log 2$ in $F$ and irrational}
\entry{127}{arctan\_half\_data}{$\theta$ in $F$ and irrational}
\entry{155}{pi\_ridout2}{$R(\pi)$}
\entry{158}{log2\_ridout2}{$R(\log 2)$}
\entry{161}{arctan\_half\_ridout2}{$R(\theta)$}
\entry{164}{pi\_two\_sided\_blocks\_pow}{(3) for $\pi$}
\entry{172}{pi\_two\_sided\_blocks\_logb}{(4) for $\pi$}
\entry{180}{pi\_mixed\_radix\_runs}{Extreme runs for $\pi$}
\entry{188}{pi\_uniform\_periodic\_blocks}{Periodic segments for $\pi$}
\entry{191}{pi\_fixed\_base\_exponent\_eq\_one}{$E_d(\pi)=1$}
\entry{195}{log2\_two\_sided\_blocks\_pow}{(3) for $\log 2$}
\entry{203}{log2\_two\_sided\_blocks\_logb}{(4) for $\log 2$}
\entry{211}{log2\_fixed\_base\_exponent\_eq\_one}{$E_d(\log 2)=1$}
\entry{215}{arctan\_half\_two\_sided\_blocks\_pow}{(3) for $\theta$}
\entry{223}{arctan\_half\_two\_sided\_blocks\_logb}{(4) for $\theta$}
\entry{231}{arctan\_half\_fixed\_base\_exponent\_eq\_one}{$E_d(\theta)=1$}
\bottomrule\end{tabular*}\par
\endgroup
\Needspace{21\baselineskip}\subsection{The unified beta file}
Lines 40 through 150 assume irrationality of the target, including for $\Omega$ and $\rho$.
\par\smallskip\begingroup\fontsize{9.4}{10.15}\selectfont
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.00}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rll@{}}
\indexhead
\sourcefile{periods/Ridout2Beta.lean}{Ridout2Beta}
\entry{20}{beta\_rational\_mem\_public}{$B_{a,b;m}\in F$}
\entry{24}{betaQ\_mem\_public}{Complex beta at positive rationals in $F$}
\entry{28}{beta\_fifth\_mem\_public}{$B_5\in F$}
\entry{31}{beta\_seventh\_mem\_public}{$B_7\in F$}
\entry{34}{omega\_mem\_public}{$\Omega\in F$}
\entry{37}{pi\_div\_omega\_mem\_public}{$\rho\in F$}
\entry{40}{beta\_rational\_ridout2}{$R(B_{a,b;m})$}
\entry{46}{beta\_rational\_two\_sided\_blocks\_pow}{(3) for $B_{a,b;m}$}
\entry{57}{beta\_rational\_two\_sided\_blocks\_logb}{(4) for $B_{a,b;m}$}
\entry{68}{beta\_rational\_fixed\_base\_exponent\_eq\_one}{$E_d(B_{a,b;m})=1$}
\entry{75}{beta\_fifth\_ridout2}{$R(B_5)$}
\entry{79}{beta\_fifth\_two\_sided\_blocks\_pow}{(3) for $B_5$}
\entry{88}{beta\_fifth\_two\_sided\_blocks\_logb}{(4) for $B_5$}
\entry{97}{beta\_fifth\_fixed\_base\_exponent\_eq\_one}{$E_d(B_5)=1$}
\entry{102}{beta\_seventh\_ridout2}{$R(B_7)$}
\entry{106}{beta\_seventh\_two\_sided\_blocks\_logb}{(4) for $B_7$}
\entry{115}{omega\_ridout2\_cond}{$R(\Omega)$}
\entry{119}{omega\_two\_sided\_blocks\_logb\_cond}{(4) for $\Omega$}
\entry{128}{pi\_div\_omega\_ridout2}{$R(\rho)$}
\entry{132}{pi\_div\_omega\_two\_sided\_blocks\_pow}{(3) for $\rho$}
\entry{141}{pi\_div\_omega\_two\_sided\_blocks\_logb}{(4) for $\rho$}
\entry{150}{pi\_div\_omega\_fixed\_base\_exponent\_eq\_one}{$E_d(\rho)=1$}
\entry{156}{beta\_one\_one\_not\_ridout}{$\neg R(B(1,1))$}
\bottomrule\end{tabular*}\par
\endgroup
\Needspace{21\baselineskip}\subsection{The independent lemniscate argument}
The six results in \id{Ridout2Omega} use the earlier lemniscate theorem.
The selected \id{SignedBins} declarations are in \id{LemniscateDyadic}.
\par\smallskip\begingroup\fontsize{9.4}{10.15}\selectfont
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.00}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rll@{}}
\indexhead
\sourcefile{lemniscate/Ridout2Omega.lean}{Ridout2Omega}
\entry{11}{omega\_ridout2}{$R(\Omega)$}
\entry{16}{omega\_two\_sided\_blocks\_pow}{(3) for $\Omega$}
\entry{25}{omega\_two\_sided\_blocks\_logb}{(4) for $\Omega$}
\entry{33}{omega\_uniform\_periodic\_blocks}{Periodic segments}
\entry{36}{omega\_mixed\_radix\_runs}{Mixed-radix runs}
\entry{44}{omega\_fixed\_base\_exponent\_eq\_one}{$E_d(\Omega)=1$}
\addlinespace[3pt]
\sourcefile{lemniscate/LemniscateDyadic/SignedBins.lean}{LemniscateDyadic}
\entry{174}{ExcludesProfileTuple}{Tuple hypotheses}
\entry{187}{omega\_signed\_of\_capacity}{General offset}
\entry{393}{omega\_siegel\_landau\_twosided\_finite\_S\_symmetric}{Symmetric}
\entry{400}{omega\_siegel\_landau\_twosided\_finite\_S\_symmetric\_sharp}{Refined symmetric}
\entry{407}{omega\_siegel\_landau\_twosided\_finite\_S\_signed}{Signed}
\entry{414}{omega\_siegel\_landau\_twosided\_finite\_S\_signed\_sharp}{Theorem 5}
\entry{472}{omega\_signed\_nonprime}{Nonprime support}
\bottomrule\end{tabular*}\par
\endgroup
\begingroup
\small
\bibliographystyle{unsrt}
\bibliography{references}
\endgroup
\end{document}